\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{xcolor,hyperref}
\definecolor{ink}{HTML}{175169}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdftitle={Arithmetic from ratios on a common domain},pdfauthor={Etsuo Kato}}
\providecommand{\tightlist}{\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}}
\usepackage{longtable,booktabs,array,calc,needspace}
\title{\bfseries Arithmetic from ratios on a common domain}
\author{Etsuo Kato}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}

An increasing homeomorphism \(h:(1,\infty)\to(0,\infty)\) gives a table
of ratios \(h(a)/h(b)\) whose outputs can be reused as inputs. At either
endpoint, tests on squares and cubes characterize when a limiting
operation defines positive arithmetic on the original domain with its
original multiplication. The addition obtained is
\((x^\alpha+y^\alpha)^{1/\alpha}\), where \(\alpha\) is the regular
variation index of \(\log\circ h^{-1}\) at the corresponding endpoint.
Three families with the same index exhibit different requirements for
recovering ordinary addition.

Suppose \(h_0\) passes an endpoint test with index one. For any infinite
set \(S\) of positive exponents, consider the profiles
\(h^{[p]}(a)=h_0(a^{1/p})^p\) for \(p\in S\). A single formula with
finitely many real parameters that may vary with \(p\) recovers ordinary
addition from each of these tables if and only if the table for \(h_0\)
defines the exponential function without parameters. In that case naming
\(2\) suffices.

For \(h(a)=(\log a)\exp(q(\log\log a))\) with continuous nonconstant
periodic \(q\) and \(h\) strictly increasing, both tests fail. We
recover the period group from the table and use its action to define
ordinary exponentiation, addition and the positive integers uniformly
without parameters. With real parameters the definable sets are exactly
the projective sets.

\end{abstract}


\section{The question}\label{the-question}

If a table reports ratios, can its entries be used to add two numbers?
The distinction between an arithmetic copy and the original numerical
labels matters even for structures with no nontrivial automorphisms.

Gronau {[}1, §4{]} describes how Frege's work on iteration led to the
additive Sincov equation \(\psi(a,b)+\psi(b,c)=\psi(a,c)\). Its
multiplicative form is \(r(a,b)r(b,c)=r(a,c)\) {[}1, §2{]}. For
group-valued solutions, fixing \(o\) and taking \(h(a)=r(a,o)\) gives
\(r(a,b)=h(a)h(b)^{-1}\). Right division on a group recovers the group
by terms {[}2{]}. Here the inputs and outputs can use different
coordinates.

Throughout, \(h\) is an increasing homeomorphism from \(U=(1,\infty)\)
onto \(D=(0,\infty)\). Put

\[
R_h(a,b,t)\ \Longleftrightarrow\ a,b\in U,\quad t=h(a)/h(b).
\]

The language of \(\mathcal M_h=(D;R_h)\) contains only this relation and
equality. A definition is parameter-free unless indicated. Uniformity
means that one formula works throughout the stated class. Ordinary
arithmetic refers to the given numerical labels on \(D\). A copy of
positive arithmetic is a structure isomorphic to \((D;<,+,\cdot)\),
possibly by an externally specified bijection.

\needspace{4\baselineskip}\noindent\textbf{Proposition 1. What composition gives.}\par\nopagebreak
For every such \(h\), multiplication, order and \(1\) are uniformly
definable.

\textbf{Proof.} Use the first projection for \(U\). Define \(M(u,v,w)\)
by

\[
\exists a,b,c\ [R_h(a,b,u)\land R_h(b,c,v)\land R_h(a,c,w)].
\]

Cancellation gives \(w=uv\). Conversely choose any \(c\in U\), then use
surjectivity to take \(h(b)=v h(c)\) and \(h(a)=u h(b)\). This realizes
every product. The multiplicative identity is unique, division is the
inverse graph of multiplication, and \(x<y\) means \(y/x\in U\).
\(\square\)

Multiplying \(h\) by a positive constant leaves the table unchanged. For
\(a\in U\) write

\[
J=h^{-1},\qquad H_a(b)=h(b)/h(a),\qquad J_a(x)=J(x\,h(a)).
\]

The table gives both \(H_a\) and its inverse \(J_a\) with parameter
\(a\). Define

\[
P_a(x,y)=H_a(J_a(x)J_a(y)).
\]

Equivalently, find \(b,c\) with \(R_h(b,a,x)\) and \(R_h(c,a,y)\) and
read the output at \((bc,a)\). For \(h=\log\) this already gives \(x+y\)
for every \(a\). In general we let \(a\) approach \(1\) from above.

\textbf{Related work.}

The construction shares the multiplication near the identity and
subsequent inversion of {[}3, §9.2, (9.3){]}. There multiplication is
first obtained in an auxiliary coordinate. Here Proposition 1 gives
ordinary multiplication directly. The analytic ingredients belong to
regular variation {[}4{]}. The two-scale criterion for monotone
functions is classical {[}4, Theorem 1.10.2{]}. We include its proof in
the form needed here to make explicit which tests can be expressed in
the table. The inverse-of-a-sum limit also occurs in the upper-tail
analysis of Archimedean copulas {[}5, proof of Theorem 4.1{]}, with
generator \(s\mapsto\varphi(1-s)\) in place of \(\log J(s)\). We need no
convexity assumption.

Compare the study of reducts over the reals {[}6{]}. For a \(C^2\)
profile the existence of a field on some interval with parameters
already follows from Hieronymi and Walsberg {[}8, preprint, Fact 1.1{]},
who credit the argument to Marker, Peterzil and Pillay {[}9, §3{]}.
Indeed, transport the entire structure by the external logarithm.
Proposition 1 gives the ordered additive group of the reals, and fixing
\(v>0\) gives the function \(u\mapsto G(u)-G(v)\) on the positive ray,
where \(G(u)=\log h(e^u)\). It is \(C^2\) and cannot be affine since
\(G(u)\to-\infty\) as \(u\downarrow0\). Thus the cited result applies
without o-minimality. Taking the positive cone yields an arithmetic
copy.

Our endpoint construction requires no differentiability and preserves
the whole domain, its order and its multiplication without parameters.
It characterizes when a specific limit produces such a copy. Section 5
gives a different route when both tests fail.

Hieronymi and Tychonievich {[}10, preprint, Theorem A{]} give a
criterion for coding subsets of a closed discrete set in an expansion of
the ordered real line. It uses a map with dense image in an open
interval and a function whose prescribed fibers have interior in each
test interval. Under their hypotheses, for each fixed \(m\) the proof
gives a definable family \(Y_{\mathbf r}\) indexed by triples of reals
that represents every nonempty subset of the \(m\)th power of the
discrete set {[}10, preprint, §3, Proposition 7{]}. The empty set can be
included by a separate case. The triple depends on the subset. When the
initial data are parameter-free, quantifying the triple also allows
quantification over those subsets without naming a particular code.
Section 5 uses the same distinction between a code and a defining
formula.

Their Theorem B recovers multiplication in the ordered additive group of
the reals expanded by the positive integers and one scalar map
\(u\mapsto c u\) for a non-quadratic irrational \(c\). Theorem 14 below
starts with a ratio table, extracts a family of maps \(u\mapsto c^n u\)
with variable integer index, and returns to the original numerical
labels. One construction works for all \(c>1\), including rational and
quadratic irrational values. We do not invoke Theorem A or B in the
proof.

Theorem 14 shares with {[}15, Lemma 6.1{]} the idea of recovering
integers from the periods of a continuous function. There, once addition
is available, limiting increments of a transition map detect the
positive periods. See also the dichotomy in {[}16, Proposition 3.1{]}
and the periodic example following it. The pairs in {[}16, Theorem
1.1{]} illustrate the other case of that dichotomy. Their transition has
limiting increment \(s\) for every shift \(s\), so that test does not
isolate the integers. Instead, {[}16, Theorem 1.1(3){]} defines the
integers without parameters by comparing differences and locating local
maxima.

Here the ratio table alone gives multiplication by composition. We test
whether the map \(\sigma_t\) supplied by a table entry preserves
multiplication, which detects the exponentials of the periods by an
exact identity (4). The resulting dilations have a variable integer
index. They let us code sets of integers before constructing
multiplication in the logarithmic coordinate and recovering ordinary
addition on the original domain.

\section{First-order tests at the two
endpoints}\label{first-order-tests-at-the-two-endpoints}

\subsection{The lower endpoint}\label{the-lower-endpoint}

\needspace{4\baselineskip}\noindent\textbf{Theorem 2. Two tests and the limiting operation.}\par\nopagebreak
The following conditions are equivalent.

\textbf{(i)} For some \(0<\alpha<\infty\) and every \(x>0\),

\[
\lim_{s\downarrow0}\frac{J(sx)-1}{J(s)-1}=x^\alpha. \tag{1}
\]

\textbf{(ii)} Both limits \(d_n=\lim_{a\downarrow1}H_a(a^n)\) for
\(n=2,3\) exist in \(D\), and \(d_2>1\).

\textbf{(iii)} For every \(x,y\in D\), the limit
\(L(x,y)=\lim_{a\downarrow1}P_a(x,y)\) exists in \(D\), and
\(L(1,1)>1\).

Under these conditions the limits \(d_n=\lim_{a\downarrow1}H_a(a^n)\)
exist and satisfy \(d_n=n^{1/\alpha}\) for every positive integer \(n\),
and

\[
x\boxplus y:=L(x,y)=(x^\alpha+y^\alpha)^{1/\alpha}. \tag{2}
\]

Condition (ii) is a single parameter-free first-order sentence within
the stated class of tables. The graph in (2) is uniformly parameter-free
definable. The external map \(\pi_\alpha(x)=x^\alpha\) identifies
\((D;<,\boxplus,\cdot)\) with ordinary positive arithmetic.

\textbf{Proof.} We first obtain the limit, then extract two scales from
it, and finally recover (1) from those scales.

\needspace{4\baselineskip}\noindent\textbf{Step 1. From (i) to (iii).} Put \(s=h(a)\), \(K=\log J\) and
\(f=K^{-1}\), so \(f(u)=h(e^u)\). These functions are used only in the
analysis. Both \(K\) and \(f\) are increasing homeomorphisms of \(D\),
and \(K(s)\sim J(s)-1\) at zero. We have

\[
P_a(x,y)=\frac{f(K(sx)+K(sy))}{s}.
\]

By (1), the sum inside \(f\), divided by \(K(s)\), tends to
\(x^\alpha+y^\alpha\). For \(0<l<(x^\alpha+y^\alpha)^{1/\alpha}<r\), the
ratios \(K(sl)/K(s)\) and \(K(sr)/K(s)\) tend to the strictly bracketing
values \(l^\alpha,r^\alpha\). Applying \(f\) gives \(l<P_a(x,y)<r\)
eventually. This proves (2), including \(L(1,1)=2^{1/\alpha}>1\).

\needspace{4\baselineskip}\noindent\textbf{Step 2. From (iii) to (ii).} Since \(J_a(1)=a\), we have
\(H_a(a^2)=P_a(1,1)\) and

\[
H_a(a^3)=P_a(P_a(1,1),1).
\]

To justify this moving argument, observe that \(L\) is nondecreasing in
each variable and homogeneous of degree one. Indeed, replacing \(s\) by
\(\rho s\) in Step 1's identity gives \(L(\rho x,\rho y)=\rho L(x,y)\).
For \(\rho>1\),

\[
\rho^{-1}L(x,1)\le L(x/\rho,1)\le L(x,1)
\le L(\rho x,1)\le\rho L(x,1).
\]

Thus \(L(\cdot,1)\) is continuous. Bracket \(P_a(1,1)\) between any two
positive constants strictly enclosing \(d_2=L(1,1)\). Monotonicity of
\(P_a\) and passage to the limit at the two fixed arguments give
\(d_3=L(d_2,1)\) as the bracket shrinks.

\needspace{4\baselineskip}\noindent\textbf{Step 3. From (ii) to (i).} Set \(a=e^u\). Then
\(H_a(a^n)=f(nu)/f(u)\). For comparison with {[}4, Theorem 1.10.2{]},
the positive increasing function \(F(t)=1/f(1/t)\) satisfies
\(F(nt)/F(t)=f(1/t)/f(1/(nt))\to d_n\) as \(t\to\infty\) for \(n=2,3\).
The two limits are finite and positive, and \(\log 2/\log 3\) is
irrational. Here is the direct argument at zero.

On \(G=\{2^m3^k:m,k\in\mathbb Z\}\) the limits

\[
\Lambda(v)=\lim_{u\downarrow0}f(vu)/f(u)
\]

exist and are positive. Indeed, factoring at \(wu\) gives
\(\Lambda(vw)=\Lambda(v)\Lambda(w)\) whenever both factors exist, and
replacing \(u\) by \(u/v\) gives the reciprocal rule. Also \(\Lambda\)
is nondecreasing. Put \(\beta=\log d_2/\log 2>0\). For \(v\in G\) and
\(j\ge1\), set \(m_j=\lfloor j\log_2 v\rfloor\). Then

\[
d_2^{m_j}\le \Lambda(v)^j\le d_2^{m_j+1}.
\]

Taking \(j\)th roots yields \(\Lambda(v)=v^\beta\). The group \(G\) is
dense in \(D\). Indeed \(\log 3/\log 2\) is irrational by unique
factorization, so the pigeonhole principle applied to fractional parts
of its multiples gives arbitrarily small positive elements of
\(\log G\). Their integer multiples approximate every real number.
Squeezing between elements of \(G\) now gives \(\Lambda(v)=v^\beta\) for
all \(v>0\).

For \(0<l<x^{1/\beta}<r\), we eventually have \(f(lu)<xf(u)<f(ru)\).
Applying \(K\) and putting \(s=f(u)\) yields \(l<K(xs)/K(s)<r\). This
proves (1) with \(\alpha=1/\beta\), and the formula for all \(d_n\)
follows from \(\Lambda(n)\).

\needspace{4\baselineskip}\noindent\textbf{Step 4. Translation into the table.} For a definable function
\(Q\) on \(U\), use

\[
\forall l,r\ \bigl(l<z<r\ \Rightarrow\exists b\,(b>1\land\forall a\,(1<a<b\Rightarrow l<Q(a)<r))\bigr)
\]

to express its right limit \(z\) at \(1\). Take
\(Q(a)=H_a(a^2),H_a(a^3)\) separately and quantify their limits as in
condition (ii). The square and cube use repeated multiplication only.
Neither of the numbers \(2\) and \(3\) is named. Taking
\(Q(a)=P_a(x,y)\) defines the graph in (2). The isomorphism follows from
the power laws. \(\square\)

\needspace{4\baselineskip}\noindent\textbf{Corollary 3.} If \(h(1+s)\sim Cs\) as \(s\downarrow0\) for some
\(C>0\), the construction gives ordinary addition.

\textbf{Proof.} Substituting \(s=J(t)-1\) gives \(J(t)-1\sim t/C\), so
\(\alpha=1\). \(\square\)

For example, \(h(x)=\log x+(\log x)^3\) qualifies. The following
examples explain the two restrictions in the test.

\begin{itemize}
\tightlist
\item
  \textbf{One scale can miss oscillations.} Take \(h(a)=f(\log a)\) with
  \(f(u)=u\exp(\varepsilon\sin(2\pi\log_2 u))\) and
  \(0<\varepsilon<\log 2/(2\pi)\). The logarithmic derivative
  \(uf'(u)/f(u)\) is positive and \(f(u)/u\) is bounded above and away
  from zero. Thus \(h\) is an increasing homeomorphism from \(U\) onto
  \(D\). We have \(f(2u)=2f(u)\), whereas \(f(3u)/f(u)\) is a
  nonconstant periodic function of \(\log_2 u\) since \(\log_2 3\) is
  not an integer. The cube limit fails.
\item
  \textbf{A degenerate limit.} Let \(K(s)=e^{-1/s}\) for \(0<s\le1\),
  extend it by \(K(s)=e^{-1}+s-1\) for \(s>1\), and set \(J=\exp K\),
  \(h=J^{-1}\). For \(m=\max(x,y)\) and \(r>m\), the sum \(K(sx)+K(sy)\)
  lies between \(K(sm)\) and \(2K(sm)<K(sr)\) for small \(s\). Thus
  \(L(x,y)=m\). In fact whenever all limits exist and \(L(1,1)=1\),
  monotonicity and homogeneity give \(m\le L(x,y)\le L(m,m)=m\), since
  \(P_a(x,y)\ge m\).
\end{itemize}

\subsection{The test at infinity}\label{the-test-at-infinity}

\needspace{4\baselineskip}\noindent\textbf{Theorem 4. The upper endpoint.}\par\nopagebreak
Replace \(a\downarrow1\) in Theorem 2(ii) and (iii) by \(a\to\infty\).
The resulting two conditions are equivalent to each other and to

\[
\lim_{s\to\infty}\frac{K(sx)}{K(s)}=x^{\alpha_\infty}
\quad(x>0),\qquad K=\log J,\quad 0<\alpha_\infty<\infty.
\]

The limiting operation is
\((x^{\alpha_\infty}+y^{\alpha_\infty})^{1/\alpha_\infty}\) and the
corresponding limits for integer powers are \(n^{1/\alpha_\infty}\).
Both the test and the operation are uniformly parameter-free definable.

\textbf{Proof.} As \(a\to\infty\), both \(s=h(a)\) and \(u=\log a\) tend
to infinity. Step 1 uses the ratio for \(K\) directly, without any
comparison to \(J-1\). The homogeneity and continuity argument of Step 2
is unchanged. In Step 3 the ratios \(f(vu)/f(u)\) are now taken at
infinity. Multiplication by any fixed \(v>0\) preserves this endpoint,
so the group argument and the inversion inequalities apply verbatim. In
Step 4 replace \(1<a<b\) by \(a>b\). \(\square\)

The two indices can differ. For \(K(s)=s^2/(1+s)\), take \(J=\exp K\)
and \(h=J^{-1}\). Then \(K\) increases from zero to infinity, with
\(K(s)\sim s^2\) at zero and \(K(s)\sim s\) at infinity. The two
operations are \(\sqrt{x^2+y^2}\) and \(x+y\), respectively.

For the degenerate example above, \(K(s)=s+e^{-1}-1\) for \(s>1\). Thus
the very same table gives \(\max(x,y)\) at the lower endpoint and
ordinary addition at infinity. In contrast, in the oscillating example
the cube ratio fails to converge at either endpoint.

\section{Identifying the original
coordinates}\label{identifying-the-original-coordinates}

\needspace{4\baselineskip}\noindent\textbf{Proposition 5. The coordinate map and rigidity.}\par\nopagebreak
Fix either endpoint and suppose its test succeeds. Write \(\alpha\) for
the index there and \(\boxplus\) for its operation. Ordinary addition is
definable if and only if \(\pi_\alpha\) is definable. This equivalence
also holds over any fixed parameter set.

If \(g\) passes the same endpoint test with index \(\beta\), put
\(\gamma=\alpha/\beta\). Then \(\mathcal M_h\) and \(\mathcal M_g\) are
isomorphic exactly when

\[
g(x^\gamma)=C h(x)^\gamma\qquad(x>1)
\]

for some \(C>0\). The only possible isomorphism is
\(x\mapsto x^\gamma\). In particular each structure is rigid.

\textbf{Proof.} Given \(\pi_\alpha\), compute
\(x+y=\pi_\alpha(\pi_\alpha^{-1}(x)\boxplus\pi_\alpha^{-1}(y))\).
Conversely, with ordinary addition available, positive differences are
definable by inverse addition. Then

\[
\pi_\alpha(x)=\lim_{t\downarrow0}
\frac{((tx)\boxplus1)-1}{(t\boxplus1)-1}.
\tag{3}
\]

Indeed \((1+w^\alpha)^{1/\alpha}-1\sim w^\alpha/\alpha\) as
\(w\downarrow0\). Taking \(w=tx\) and \(w=t\) proves (3). Both
differences are positive. The limit at zero uses the interval test of
Theorem 2, Step 4, with
\(\exists b\in D\,\forall t\in D\,(t<b\Rightarrow\cdots)\). This
construction works at either endpoint.

Any table isomorphism preserves the uniform arithmetic copy. Conjugating
by the two external coordinate maps gives an automorphism of ordinary
ordered positive arithmetic. It fixes every positive rational and
therefore every positive real by density. The original isomorphism must
be \(\pi_\beta^{-1}\pi_\alpha\). Substitution into the table gives
\(g(x^\gamma)/g(y^\gamma)=(h(x)/h(y))^\gamma\). Fixing \(y\) gives the
displayed condition, which conversely preserves the relation in both
directions. \(\square\)

\needspace{4\baselineskip}\noindent\textbf{Corollary 6.} On any class passing a fixed endpoint test where
the exponential function of the arithmetic copy restricted to positive
arguments is uniformly definable, naming the ordinary point \(2\)
suffices to define ordinary addition uniformly.

\textbf{Proof.} Work in coordinates \(u=\pi_\alpha(x)\). The named point
becomes \(c=2^\alpha\), while the copy element \(1\boxplus1\) becomes
the usual \(1+1=2\). Hence \(\alpha=\log c/\log(1+1)\) is available
there. Positive powers \(u^v\) are definable by \(\exp(v\log u)\) for
\(u>1\), by reciprocation for \(u<1\), and by \(1\) at \(u=1\). The
operation \((u^{1/\alpha}+v^{1/\alpha})^\alpha\) in these coordinates
pulls back to ordinary addition. \(\square\)

\section{Three families with the same endpoint
index}\label{three-families-with-the-same-endpoint-index}

Fix \(p>0\). In each row the index is \(1/p\). Write \(A=a^{1/p}\),
\(B=b^{1/p}\) and \(T=t^{1/p}\) for the coordinates of a table entry.
These are external changes of labels. In these coordinates the
arithmetic copy is ordinary positive arithmetic.

{\small\renewcommand{\arraystretch}{1.25}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.22}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.29}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.49}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Profile \(h(a)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Transformed output \(T\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Parameter-free recovery for an individual \(p\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((\log a)^p\) & \(\log A/\log B\) & Exactly when \(p\) is
parameter-free definable in \(\mathbb R_{\exp}\) \\
\((a-1)^p\) & \((A^p-1)/(B^p-1)\) & Every \(p>0\) \\
\((a^{1/p}-1)^p\) & \((A-1)/(B-1)\) & Exactly when \(p\) is rational \\
\end{longtable}}

Uniformity across exponents gives a different comparison. Naming \(2\)
suffices in the first row. No parameter is needed in the second. In the
third, irrational exponents remain impossible even with parameters, and
no single formula works on any infinite set of rational exponents even
with adjustable parameters.

The inverse profiles are respectively \(\exp(t^{1/p})\), \(1+t^{1/p}\)
and \((1+t^{1/p})^p\), proving the index assertion by expansion at zero.
The middle column follows by taking the \(p\)th root of each original
ratio. By Proposition 5, recovery in any row is equivalent to defining
\(u\mapsto u^{1/p}\) in the transformed structure, or equivalently its
inverse \(u\mapsto u^p\). Indeed conjugating a power map by another
power map leaves it unchanged.

\subsection{Powers of the
logarithm}\label{powers-of-the-logarithm}

Write \(\mathcal N_p=\mathcal M_{h_p}\) with \(h_p(x)=(\log x)^p\),
\(p>0\). Let \(\mathbb R_{\exp}\) denote the ordered real field with its
exponential function.

\needspace{4\baselineskip}\noindent\textbf{Lemma 7. The base structure.}\par\nopagebreak
For each \(n\ge1\), a set \(S\subseteq D^n\) is parameter-free definable
in \(\mathcal N_1\) exactly when it is parameter-free definable in
\(\mathbb R_{\exp}\).

\textbf{Proof.} One direction follows from the formula for \(R_{h_1}\).
In the other direction Proposition 1 and \(P_a(x,y)=x+y\) for \(h=\log\)
give ordinary positive arithmetic. For any \(a>1\) use \(J_a(t)=a^t\).
Its derivative at \(1\) is the limit of \((J_a(t)-a)/(t-1)\) as
\(t\downarrow1\). Both differences are positive since \(t>1\) and
\(J_a(t)>J_a(1)=a\). Thus \(J_a'(1)/a=\log a\). Positive subtraction in
this formula uses the inverse graph of addition. Inverting the resulting
function defines exponential on positive arguments. To handle arbitrary
real quantification, represent \(u-v\) by a pair of positives and
identify pairs by \(u+v'=u'+v\). Addition, multiplication and order are
given by the usual pair formulas. The exponential of a pair is
represented by the positive value \(\exp(u)/\exp(v)\), with a positive
value \(r\) coded by \((r+1,1)\). The same definable embedding
\(x\mapsto[(x+1,1)]\) identifies the original positive variables with
their codes, so translating formulas introduces no parameters.
\(\square\)

\needspace{4\baselineskip}\noindent\textbf{Theorem 8. The cost of identifying the original addition.}\par\nopagebreak
For every \(p>0\) the following are equivalent.

\textbf{(i)} Ordinary addition on \(D\) is parameter-free definable in
\(\mathcal N_p\).

\textbf{(ii)} The ordinary point \(2\) is parameter-free definable in
\(\mathcal N_p\).

\textbf{(iii)} The number \(p\) is parameter-free definable in
\(\mathbb R_{\exp}\).

All \(\mathcal N_p\) are mutually isomorphic and rigid. The set of \(p\)
for which ordinary addition is definable is countably infinite.

\textbf{Proof.} The power map \(j_p(x)=x^{1/p}\) is an isomorphism
\(\mathcal N_p\to\mathcal N_1\) since the ratio of the logarithms of the
transformed arguments is unchanged and the output is raised to \(1/p\).
Rigidity follows from Proposition 5.

The first assertion implies the second since \(1\) is definable. The
second implies that \(2^{1/p}\) is definable in \(\mathcal N_1\). In
\(\mathbb R_{\exp}\) we can therefore define \(p=\log 2/\log(2^{1/p})\).
Conversely, if \(p\) is definable there, then by Lemma 7 the operation

\[
(u,v)\longmapsto (u^p+v^p)^{1/p}
\]

is definable in \(\mathcal N_1\). Pulling its graph back by the
isomorphism gives ordinary addition on \(\mathcal N_p\). There are only
countably many formulas in the language of the real exponential field
and all positive rationals are definable. \(\square\)

\needspace{4\baselineskip}\noindent\textbf{Corollary 9.} No single parameter-free formula defines ordinary
addition for even two distinct members of this family. Naming the point
\(2\) suffices for a single formula for the whole family.

\textbf{Proof.} An isomorphism between distinct members sends \(2\) to a
nontrivial power of \(2\). A common parameter-free definition of
addition would preserve \(1+1\). With a named \(2\), in the target
\(\mathcal N_1\) the extra constant has value \(c=2^{1/p}\). Compute
\(p\) there by the uniform expression \(\log(1+1)/\log c\) and use the
operation in Theorem 8. The same formula transports back for every
\(p\). \(\square\)

In fact \(J_a(x)=a^{x^{1/p}}\), so \(P_a(x,y)=(x^{1/p}+y^{1/p})^p\) even
before taking a limit. Condition (i) of Theorem 2 holds with
\(\alpha=1/p\). Theorem 2 gives the transported copy for \emph{every}
\(p\), including those for which the conditions of Theorem 8 fail. This
provides a concrete distinction between rigidity, the existence of a
definable arithmetic copy and the definability of a prescribed
operation.

\subsection{Powers of the distance from
one}\label{powers-of-the-distance-from-one}

\needspace{4\baselineskip}\noindent\textbf{Proposition 10.} For \(h(a)=(a-1)^p\), one parameter-free
formula defines ordinary addition for all \(p>0\).

\textbf{Proof.} In the middle row fix any \(B>1\) and write
\(q_B(A)=(A^p-1)/(B^p-1)\) for the output. The arithmetic copy allows
the two right limits

\[
\delta_B(A)=\lim_{z\downarrow A}\frac{q_B(z)-q_B(A)}{z-A},
\qquad E_B=\lim_{z\downarrow1}\frac{q_B(z)}{z-1}.
\]

All differences are positive. External differentiation gives
\(\delta_B(A)=pA^{p-1}/(B^p-1)\) and \(E_B=p/(B^p-1)>0\). Consequently
\(A \delta_B(A)/E_B=A^p\). The endpoint formula never evaluates the
table at \(1\). Quantify \(B>1\) existentially, since the answer is
independent of it. Extend the power map by reciprocation below \(1\) and
fix \(1\). Its inverse is definable, so the uniform construction in
Proposition 5 applies. \(\square\)

\subsection{A family for which naming points can
fail}\label{a-family-for-which-naming-points-can-fail}

\needspace{4\baselineskip}\noindent\textbf{Lemma 11. A degree bound for power graphs.}\par\nopagebreak
Suppose \(\Gamma_p=\{(u,u^p):u>0\}\), \(p>0\), has a Boolean description
by polynomial sign tests over the reals. If the sum of the total degrees
of the nonzero polynomials is at most \(N\), then \(p\) is rational with
reduced numerator and denominator at most \(N\).

\textbf{Proof.} Replace sign tests on identically zero polynomials by
their truth values. Wherever the remaining polynomials are all nonzero,
their signs are locally constant. Since the graph has empty interior,
their product must vanish on the graph. It is a nonzero polynomial of
degree at most \(N\).

After collecting monomials and substituting \(v=u^p\), two distinct
terms must have the same exponent. Otherwise division by the highest
power and passage to infinity would give a nonzero leading coefficient
equal to zero. Hence

\[
i+pj=i'+pj',\qquad p=\frac{i'-i}{j-j'},\qquad
1\le |i'-i|\le N,\quad 1\le |j-j'|\le N.
\]

Both differences are nonzero because the terms are distinct and \(p>0\).
\(\square\)

\needspace{4\baselineskip}\noindent\textbf{Theorem 12.} For \(g_p(a)=(a^{1/p}-1)^p\), ordinary addition is
definable with real parameters if and only if \(p\) is rational. In that
case no parameters are needed for the individual structure.

\textbf{Proof.} The last transformed table is semialgebraic and defines
ordinary positive arithmetic in the transformed coordinates by Theorem
2. For rational \(p=m/n>0\), the graph \(v^n=u^m\) on positives defines
the required power. Conversely, recovery of the original addition would
define \(\Gamma_p\) in the transformed table by Proposition 5. Every
table atom translates to polynomial conditions, so the
Tarski--Seidenberg theorem {[}7{]} gives a semialgebraic description
even with real parameters. Apply Lemma 11. \(\square\)

For instance, at \(p=\sqrt2\) the first row permits parameter-free
recovery by Theorem 8, the second does so uniformly, and the third
forbids recovery even with parameters. The numerical index alone cannot
decide the question.

\needspace{4\baselineskip}\noindent\textbf{Theorem 13. Uniformity in the third family.}\par\nopagebreak
Let \(\varnothing\ne S\subseteq(0,\infty)\) and take
\(g_p(a)=(a^{1/p}-1)^p\) for \(p\in S\). The following are equivalent.

\textbf{(i)} One formula with a fixed finite tuple of parameter
variables defines ordinary addition for every \(p\in S\) after a
suitable choice of the tuple for each \(p\).

\textbf{(ii)} \(S\) is a finite subset of the positive rationals.

\textbf{(iii)} One formula with the ordinary point \(2\) named defines
ordinary addition throughout \(S\).

Without parameters, a common formula exists exactly for a singleton
consisting of a rational exponent.

\textbf{Proof.} We first bound the possible exponents of one formula. We
then show how a single named point selects among finitely many
possibilities.

\textbf{Necessity.} Assume (i). Proposition 5 converts the proposed
formula for addition into one for the inverse of \(\pi_{1/p}\),
uniformly in \(p\). Transporting by \(x\mapsto x^{1/p}\) sends the
parameters to their images and leaves this inverse power map unchanged.
The resulting graphs

\[
\Gamma_p=\{(u,u^p):u>0\}
\]

are therefore instances of one formula in the same transformed table
\(T=(A-1)/(B-1)\). Translate it into the ordered real field and
eliminate quantifiers with the parameter variables still free {[}7{]}.
The resulting Boolean description uses a fixed finite list of
polynomials in the two coordinates and the parameters.

Let \(N\) be the sum of the total degrees in this list. Specialization
can only lower degrees or make a polynomial identically zero. Lemma 11
bounds the reduced numerator and denominator of every \(p\in S\) by
\(N\). This proves (ii).

\textbf{Sufficiency.} Assume (ii). In the transformed coordinates the
named point becomes \(c=2^{1/p}\) and the arithmetic copy supplies
\(\mathbf{2}=1+1\). For each candidate \(m/n\in S\) with positive
integers \(m,n\), the test \(c^m=\mathbf{2}^n\) holds exactly when
\(p=m/n\). A finite disjunction selects the corresponding rational power
graph of Theorem 12 and hence the required addition. This proves (iii),
which implies (i).

Finally the isomorphism \(x\mapsto x^{q/p}\) between the tables for
\(p\) and \(q\) takes \(2\) to \(2^{q/p}\). If a common parameter-free
definition existed, it would preserve \(1+1\), forcing \(p=q\). The
singleton case follows from Theorem 12. \(\square\)

\subsection{Uniform families of
powers}\label{uniform-families-of-powers}

Miller's growth dichotomy {[}12{]} and his finiteness theorem {[}13,
Proposition 5.2{]} give a useful comparison (see also {[}14, preprint,
Theorem 3.2 and Fact 3.3{]}). In a polynomially bounded o-minimal
expansion of the real field, the nonzero eventual power asymptotics of a
single definable family involve only finitely many exponents. In
particular, only finitely many distinct positive powers \(x\mapsto x^p\)
can occur as members of such a family. One may extend functions on the
positive ray by zero elsewhere. The finiteness conclusion in Theorem 13
thus has a classical explanation in the semialgebraic case. Lemma 11
also bounds the reduced numerators and denominators explicitly.

The first and third rows of the table in Section 4 both arise by
transforming one profile \(h_0\) into \(h^{[p]}(a)=h_0(a^{1/p})^p\). For
\(h_0=\log\) this gives \(p^{-p}(\log a)^p\), which has exactly the same
table as \((\log a)^p\). For \(h_0(a)=a-1\) it gives \(g_p\) exactly.
Proposition 17 in Section 6.2 characterizes uniform recovery on any
infinite set of exponents in this construction. Even if the formula can
use a fixed number of adjustable parameters, the deciding condition is
parameter-free definability of the exponential in the base table. The
proof uses no o-minimality.

\section{Recovery when both endpoint tests
fail}\label{recovery-when-both-endpoint-tests-fail}

\needspace{4\baselineskip}\noindent\textbf{Theorem 14. Continuous log-periodic profiles.}\par\nopagebreak
Let \(q:\mathbb R\to\mathbb R\) be continuous, nonconstant and periodic
with a positive period. Suppose that

\[
f(u)=u\exp(q(\log u))\quad(u>0)
\]

is strictly increasing, and put \(h(a)=f(\log a)\) for \(a>1\). Neither
endpoint test succeeds. Nevertheless the graph of ordinary
exponentiation \((x,r)\mapsto x^r\) on \(D^2\), ordinary addition on
\(D\) and the set of ordinary positive integers are uniformly
parameter-free definable in \(\mathcal M_h\).

The sine example of Section 2.1 satisfies the hypotheses. A nonsmooth
example is \(q(v)=\tfrac12\operatorname{dist}(v,\mathbb Z)\). Indeed
\(v+q(v)\) is strictly increasing because \(q\) is Lipschitz with
constant \(1/2\).

\textbf{Proof.} We first identify the scales at which a map supplied by
the table preserves multiplication. They give the integers in a
logarithmic coordinate and, crucially, an operation that rescales by a
power with a variable integer exponent. We use this operation to
construct multiplication in that coordinate. The final step identifies
its elements with the original numerical labels. Logarithms and ordinary
powers in the verification are external until explicitly recovered.

\needspace{4\baselineskip}\noindent\textbf{Step 1. Endpoint failure.} Since \(q\) is bounded, \(f(u)/u\) is
bounded above and bounded away from zero. Thus \(h\) is an increasing
homeomorphism from \(U\) onto \(D\). For \(n=2,3\),

\[
H_a(a^n)=\frac{f(nu)}{f(u)}
=n\exp(q(\log u+\log n)-q(\log u)),\qquad u=\log a.
\]

A periodic function of \(\log u\) having a limit at either end is
constant, by translating each argument through whole periods. If the
ratio is constant, the difference in the exponent is constant and hence
zero by iteration and boundedness. Convergence of both ratios at one end
would make \(\log 2\) and \(\log 3\) periods of \(q\). Their integer
span is dense by Theorem 2, Step 3, contradicting continuity and
nonconstancy.

\needspace{4\baselineskip}\noindent\textbf{Step 2. Detecting periods in the table.} For \(t\in D\) and
\(x\in U\) let \(\sigma_t(x)\) be the unique \(y\in U\) with
\(R_h(y,x,t)\). Define

\[
\mathcal P=\{t\in D:\ \forall x,y\in U,\quad \sigma_t(xy)=\sigma_t(x)\sigma_t(y)\}. \tag{4}
\]

In external logarithmic coordinates, \(\sigma_t\) acts by
\(s_t(u)=f^{-1}(t f(u))\) on \(D\). Condition (4) says precisely that
\(s_t\) is additive there. An increasing additive map on \(D\) equals
\(\lambda u\) with \(\lambda=s_t(1)>0\), first on positive rationals by
additivity and then everywhere by order. Thus

\[
t=\frac{f(\lambda u)}{f(u)}
=\lambda\exp(q(\log u+\log\lambda)-q(\log u))
\quad\text{for every }u>0.
\]

As in Step 1, the constant difference must vanish. Hence \(t=\lambda\)
and \(\log t\) is a period. Conversely, for any such period we have
\(f(tu)=t f(u)\), so \(\sigma_t(x)=x^t\) and (4) holds.

The periods form a closed additive subgroup by continuity. Arbitrarily
small positive periods would give a dense subgroup, forcing constancy.
Thus the infimum of the positive periods is positive and attained.
Division with remainder by this least period \(\tau\) shows that the
group is \(\tau\mathbb Z\). Consequently

\[
\mathcal P=\{c^n:n\in\mathbb Z\},\qquad
c=\exp(\tau)=\min(\mathcal P\cap U).
\]

In particular \(c\) is defined without naming a period or using an
exponential symbol.

\needspace{4\baselineskip}\noindent\textbf{Step 3. The available coordinate operations.} On labels
\(a\ge1\) use the external coordinate \(\ell(a)=\log_c a\), with range
\([0,\infty)\). In these coordinates the labels \(1,c\) represent
\(0,1\), label multiplication is addition, and
\(\mathcal P\cap[1,\infty)\) represents \(\mathbb N_0=\{0,1,\ldots\}\).
Order is unchanged. For any \(n\in\mathbb N_0\) and \(u\ge0\) we have
the single definable operation

\[
\mathrm{Sc}_n(u)=c^n u. \tag{5}
\]

For labels \(t\in\mathcal P\cap[1,\infty)\) and \(a,b\ge1\), the graph
of (5) is

\[
(a=1\land b=1)\ \lor\ (a>1\land R_h(b,a,t)).
\]

Indeed \(t=c^n\), and for \(a>1\) the output \(b=\sigma_t(a)\) satisfies
\(\ell(b)=t\ell(a)\). Thus the index is a variable in one formula,
including \(n=0\). Write \(\mathrm{Sc}_n^{-1}\) for the inverse in the
second argument. The coordinate value \(c\) is \(\mathrm{Sc}_1(1)\),
represented by the label \(\sigma_c(c)\).

We now work entirely in these coordinates. Until Step 5, only order,
addition, \(\mathbb N_0\) and (5) are used in definitions. In
particular, floors and fractional parts
\(\operatorname{frac}(u)=u-\lfloor u\rfloor\) are available by taking
the largest integer below or equal to a given value and subtracting it
by inverse addition.

\needspace{4\baselineskip}\noindent\textbf{Step 4. Coding subsets with one quantified real.} Put
\(p_i=\lfloor \mathrm{Sc}_i(1)\rfloor\). Let \(K\) be the least positive
integer with \(\mathrm{Sc}_K(1)\ge8\), and \(i_0\) the least nonnegative
integer such that \(p_{i+1}\ge p_i+K\) for every \(i\ge i_0\). These
choices are definable and exist because \(c>1\) and
\(c^{i+1}-c^i\to\infty\). Set \(r_m=p_{i_0+m}\) for \(m\in\mathbb N_0\).
For \(v\ge0\) define

\[
A_v=\{m\in\mathbb N_0:\ \operatorname{frac}(\mathrm{Sc}_{r_m}(v))\ge 1/2\}. \tag{6}
\]

Here \(1/2\) is the unique \(z\) with \(z+z=1\). The index \(r_m\) uses
no product of two variable integers.

In {[}15, Lemma 7.1{]} ternary digits code sets of integers in the real
field with \(\mathbb Z\) already available. Here we must construct the
code using only the operations of Step 3.

Every subset \(A\subseteq\mathbb N_0\) equals some \(A_v\). As in the
coding argument of {[}10, preprint, §3{]}, the code may depend on the
set. Here a single real suffices for subsets of \(\mathbb N_0\) because
the scales in (5) permit the following nested-interval construction.
Choose nested nonempty compact intervals \(I_m\subseteq[0,\infty)\) such
that \(\mathrm{Sc}_{r_m}(I_m)\) equals an integer translate of
\([1/2,3/4]\) for \(m\in A\) and of \([0,1/4]\) otherwise. Start with
translate zero at \(m=0\) and take its inverse image. Given \(I_m\), its
image under \(\mathrm{Sc}_{r_{m+1}}\) has length

\[
\tfrac14 c^{r_{m+1}-r_m}\ge\tfrac14 c^K\ge2.
\]

It therefore contains a full unit interval with integer endpoints.
Select the required subinterval there and take its inverse image to
obtain \(I_{m+1}\subseteq I_m\). Any point in the intersection codes
\(A\). Only (6) occurs in the defining formula. The intervals certify
existence of codes.

\needspace{4\baselineskip}\noindent\textbf{Step 5. Multiplication in the coordinate.} Among the sets
\(A_v\), select those containing \(0,1\), having a next element in the
set after each member, and satisfying

\[
d-b=(b-a)+2
\]

for every consecutive triple \(a<b<d\) of members. These conditions are
first-order using (6). The set of squares has a code by Step 4.
Conversely the first two elements are \(0,1\) and the successive gaps
are forced to be \(1,3,5,\ldots\). Induction gives exactly the squares,
since this increasing sequence is unbounded. The code need not be
unique. More explicitly, let \(\operatorname{SqCode}(v)\) denote these
conditions, with consecutiveness expressed by the absence of an
intervening member of \(A_v\). Then
\(\exists v\,(\operatorname{SqCode}(v)\land a\in A_v)\) defines
membership in the squares. No particular real code is named.

For \(n\in\mathbb N_0\), \(n^2\) is the unique member of the set of
squares whose next member is larger by \(n+n+1\). Integer multiplication
follows by solving \(z+z+n^2+m^2=(n+m)^2\) for \(z\). For \(x,y>0\),
coordinate multiplication is now given by

\[
xy=\sup\{\mathrm{Sc}_{i+j}^{-1}(kl):
  i,j,k,l\in\mathbb N_0,\ \mathrm{Sc}_i^{-1}(k)<x,\ \mathrm{Sc}_j^{-1}(l)<y\}. \tag{7}
\]

Only \(kl\) is a product in the defining expression, and it is an
integer product. To verify the supremum, each candidate is
\((kc^{-i})(lc^{-j})<xy\). For any fixed \(i,j\), take the largest
integers \(k,l\) satisfying the strict bounds in (7). They exist since
zero is allowed. The two approximation errors are at most \(c^{-i}\) and
\(c^{-j}\), including when a bound is exactly on the grid. Therefore

\[
0<xy-\mathrm{Sc}_{i+j}^{-1}(kl)\le y c^{-i}+x c^{-j}.
\]

The right side tends to zero as both indices grow. This proves (7),
whose supremum uses just the least-upper-bound formula in the coordinate
order. Products with zero are zero.

\needspace{4\baselineskip}\noindent\textbf{Step 6. From coordinate arithmetic to the original labels.} We
detail the standard finite-sequence construction to keep the definition
uniform in \(c\). By Step 5, pairs \((i,j)\) of nonnegative integers are
coded injectively by \((i+j)^2+j\), since the ranges for different sums
are disjoint. A real code in (6) can therefore record the graph of any
finite sequence of nonnegative integers. To express \(b=a^n\) for
positive integers \(a,n\), quantify a code assigning a unique value to
every index from \(0\) through \(n\). Require value \(1\) at zero, value
\(b\) at \(n\), and value \(a\) times the preceding value at each
successor through \(n\). This is one formula with a bounded universal
index quantifier. Existence follows from Step 4 and correctness by
induction.

For any real \(u>0\) and positive integer \(n\), the power \(u^n\) is
the supremum of \(a^n/b^n\) over positive integers \(a,b\) with
\(a/b<u\). For \(s,t>0\) the graph of \(s^t\) is now definable. For
\(s>1\) take the supremum over positive rationals \(m/n<t\) of the
unique positive roots \(z\) satisfying \(z^n=s^m\). These suprema have
the stated values by rational density and continuity. For \(s=1\) return
\(1\) and for \(s<1\) use reciprocals.

It remains to identify numerical inputs with coordinate elements. For a
label \(x>1\) define the output label \(\iota(x)\) by applying the just
constructed coordinate power to the coordinate base \(\mathrm{Sc}_1(1)\)
and the element represented by \(x\). Then

\[
\ell(\iota(x))=c^{\ell(x)}=x.
\]

Set \(\iota(1)=c\) and, for \(0<x<1\), let \(\iota(x)\) represent the
coordinate reciprocal of the value represented by \(\iota(1/x)\). Thus
\(\iota\) is a definable bijection from \(D\) to \(U\) with
\(\ell(\iota(x))=x\) throughout. Pulling back coordinate addition and
exponentiation along \(\iota\) gives the ordinary operations. Finally,

\[
x\in\mathbb N_{>0}\quad\Longleftrightarrow\quad \iota(x)\in\mathcal P\cap U.
\]

Every constant used is defined from the table or in the coordinate
arithmetic. All codes are bound variables. The formulas are independent
of \(q\) and its period. \(\square\)

\textbf{Why the index matters.} Compare the intermediate structure
consisting only of the ordered nonnegative additive ray, \(\mathbb N_0\)
and the single map \(\mathrm{Sc}_1\). By taking differences it
interprets the ordered real additive group with \(\mathbb Z\) and
multiplication by \(c\). For non-quadratic irrational \(c\), the latter
defines real multiplication by {[}10, Theorem B{]}.

For quadratic irrational \(c\) the full-line structure has decidable
theory {[}11, preprint, Theorem A{]}. For rational \(c=m/n\) the
equation \(y=cx\) reduces to \(ny=mx\) with fixed positive integers
\(m,n\), so decidability also follows from that of
\((\mathbb R;<,+,\mathbb Z)\) {[}10, preprint, p.~2{]}. The ray
structure is definable in the full-line structure without parameters, so
its theory is decidable too.

In these cases the ray structure with only \(\mathrm{Sc}_1\) cannot
define integer multiplication even with real parameters. Otherwise, for
a proposed formula with parameter tuple \(\bar b\), require its
restriction to \(\mathbb N_0\) to be the graph of a total function
\(F:\mathbb N_0^2\to\mathbb N_0\) satisfying

\[
F(x,0)=0,\qquad F(x,y+1)=F(x,y)+x.
\]

These are first-order tests on the tuple. Induction on the ordinary
integers forces every qualifying tuple to give the same product.
Existentially quantifying the tuple would then define integer
multiplication without parameters, contradicting decidability. Thus (5)
adds information beyond the single map in this reduct, even for the sine
example \(c=2\).

\needspace{4\baselineskip}\noindent\textbf{Corollary 15. Definable sets for continuous log-periodic
profiles.}\par\nopagebreak
Under the hypotheses of Theorem 14 the structure is not o-minimal and
its theory is undecidable. For each finite \(m\ge1\) its definable
subsets of \(D^m\) with real parameters are exactly the projective sets
(in the boldface sense).

\textbf{Proof.} The first two assertions follow from the infinite
discrete set of positive integers and its ordinary arithmetic, with zero
represented by a shift if needed.

For the upper bound, \(R_h\) is relatively closed in \(U^2\times D\) by
continuity, hence Borel in \(D^3\). Atomic formulas with parameters
therefore define Borel sets. Projective sets are closed under finite
Boolean operations and coordinate projections, so induction on formulas
gives the claim.

For the converse we give the standard coding argument (compare {[}10,
preprint, p.~2{]}). Analogous conclusions with real parameters appear in
{[}15, Theorem C and §7{]} and {[}16, Theorem 1.1(4){]}. Transfer (6) to
ordinary labels using \(\iota\), shifting integer indices by one if
needed. The pairing in Step 6 codes finite tuples. A Borel set has a
countable well-founded tree of complements and countable unions starting
from rational open boxes. Number the nodes by integers and code the
tree, node types and rational data by real parameters. For each point
quantify a code for the nodes assigned truth value one, imposing the box
tests, the local Boolean rules and truth at the root. Before the root
test the assignment exists and is unique by well-founded induction. Thus
Borel sets are definable with parameters. Projection and complement give
all projective sets. \(\square\)

\section{Separate sorts and power changes of
coordinates}\label{separate-sorts-and-power-changes-of-coordinates}

\subsection{Disjoint inputs and
outputs}\label{disjoint-inputs-and-outputs}

\needspace{4\baselineskip}\noindent\textbf{Proposition 16. Separate sorts.}\par\nopagebreak
With only the table relation on disjoint input and output sorts,
composition gives output multiplication. Neither ordinary order nor
ordinary addition on outputs is definable, even with parameters from
both sorts.

\textbf{Proof.} Proposition 1's product formula still works. Fix any
finite list of input parameters \(a_j\) and output parameters \(t_i\).
In the additive group of the reals let \(V\) be the rational span of
\(\log h(a_j)\) and \(\log t_i\). This space is countable. Choose
\(r>0\) outside it and extend a basis of \(V\) together with \(r\) to a
rational vector space basis of \(\mathbb R\), using the axiom of choice
for basis extension. Negating \(r\) and fixing the remaining basis
vectors gives a rational linear automorphism \(\theta\). Put
\(\kappa(t)=\exp(\theta(\log t))\). The pair

\[
a\longmapsto J(\kappa(h(a))),\qquad t\longmapsto\kappa(t)
\]

preserves the table by multiplicativity and fixes every listed
parameter. It sends \(e^r>1\) to \(e^{-r}<1\) while fixing \(1\). This
rules out order. Addition would define \(x<y\) by \(\exists z\,(x+z=y)\)
on positive outputs. Since each formula uses only finitely many
parameters, the conclusion follows. \(\square\)

For the normalized Abel functions of {[}3, §9.5{]}, the observations
\(A_b(x),A_c(b)\) need not determine \(A_c(x)\). Proposition 1 uses the
representation of every entry as a ratio of values of a single function.

\subsection{Uniform recovery under a power change of
coordinates}\label{uniform-recovery-under-a-power-change-of-coordinates}

\needspace{4\baselineskip}\noindent\textbf{Proposition 17. A converse to Corollary 6.}\par\nopagebreak
Suppose \(h_0\) passes a fixed endpoint test with index one. For \(p>0\)
put \(h^{[p]}(a)=h_0(a^{1/p})^p\). For every infinite set
\(S\subseteq D\), the following are equivalent.

\textbf{(i)} One formula with the ordinary point \(2\) named defines
ordinary addition in every \(\mathcal M_{h^{[p]}}\) for \(p\in S\).

\textbf{(ii)} The exponential function on positive arguments is
parameter-free definable in \(\mathcal M_{h_0}\).

\textbf{(iii)} There are a fixed finite arity \(k\) and a single formula
\(\varphi(u,v,w,\bar b)\) such that for each \(p\in S\) some tuple in
\(D^k\) makes this formula define ordinary addition in
\(\mathcal M_{h^{[p]}}\).

\textbf{Proof.} We transport all candidate definitions to the base
table. From them we extract a definable family of positive powers.
Having infinitely many distinct exponents lets us recover the logarithm
by a limit, even if the original exponents have no finite accumulation
point.

\needspace{4\baselineskip}\noindent\textbf{Step 1. From (ii) to (i) to (iii).} The map \(j_p(x)=x^{1/p}\)
is an isomorphism onto \(\mathcal M_{h_0}\), since

\[
\left(\frac{h^{[p]}(a)}{h^{[p]}(b)}\right)^{1/p}
=\frac{h_0(j_p(a))}{h_0(j_p(b))}.
\]

The chosen endpoint test is first-order and its operation is uniform.
The operation in the source is therefore the pullback of ordinary
addition, namely \((x^{1/p}+y^{1/p})^p\), of index \(1/p\). Under (ii)
the same parameter-free formula gives the exponential of this arithmetic
copy for each \(p\). The named point becomes \(2^{1/p}\) in the base
table, and Corollary 6 gives (i). Taking one parameter with value \(2\)
gives (iii).

\needspace{4\baselineskip}\noindent\textbf{Step 2. From (iii) to a family of powers.} Work in
\(\mathcal M_{h_0}\), which defines ordinary arithmetic by the index-one
hypothesis. For each \(p\in S\), transporting the parameters
componentwise by \(j_p\) gives a tuple for which \(\varphi\) defines

\[
F_{\bar b}(u,v)=(u^p+v^p)^{1/p}.
\]

There is no need to define \(S\) or choose a tuple as a function of
\(p\).

Retain all tuples for which \(\varphi\) defines a total binary operation
\(F_{\bar b}\) on \(D\) and

\[
\mu_{\bar b}(x)=\lim_{t\downarrow0}
\frac{F_{\bar b}(tx,1)-1}{F_{\bar b}(t,1)-1}
\]

exists in \(D\) for every \(x>0\), with both differences positive for
all sufficiently small \(t\) (depending on \(x\)), and gives a strictly
increasing multiplicative bijection of \(D\). These conditions define a
parameter-free set \(H\) of tuples by the interval test of Theorem 2.
For each transported witness, (3) gives \(\mu_{\bar b}(x)=x^p\), so the
witness belongs to \(H\).

Conversely, every \(\bar b\in H\) gives
\(\mu_{\bar b}(x)=x^{r_{\bar b}}\) for some \(r_{\bar b}>0\). Indeed,
conjugating externally by the logarithm gives an increasing additive map
on the real line, which is linear by rational density. Extra tuples may
occur, but every retained map is a power and the exponents include
\(S\).

\needspace{4\baselineskip}\noindent\textbf{Step 3. A bounded set of exponents.} Define

\[
\nu_{\bar b}(x)=\mu_{\bar b}\bigl((u\mapsto u\mu_{\bar b}(u))^{-1}(x)\bigr)
=x^{r_{\bar b}/(1+r_{\bar b})}.
\]

The inverse exists since the inner map is \(u\mapsto u^{1+r_{\bar b}}\).
The right derivative

\[
\lambda_{\bar b}=\lim_{x\downarrow1}\frac{\nu_{\bar b}(x)-1}{x-1}
=\frac{r_{\bar b}}{1+r_{\bar b}}
\]

is uniformly definable using positive differences. These values form an
infinite subset of \((0,1)\) because \(r\mapsto r/(1+r)\) is injective.
Partitioning the unit interval into arbitrarily short subintervals shows
that their positive differences accumulate at zero.

\needspace{4\baselineskip}\noindent\textbf{Step 4. Eliminating the tuples.} For \(u>1\) and
\(\bar b,\bar a\in H\) with
\(\delta=\lambda_{\bar b}-\lambda_{\bar a}>0\), set

\[
Q(u,\bar b,\bar a)=
\frac{\nu_{\bar b}(u)/\nu_{\bar a}(u)-1}{\delta}
=\frac{u^\delta-1}{\delta}.
\]

All differences are positive. Define \(z\) by requiring that for all
\(l,m\in D\) with \(l<z<m\) there exists \(\eta>0\) such that for
\emph{every} pair in \(H^2\) with
\(0<\lambda_{\bar b}-\lambda_{\bar a}<\eta\) we have
\(l<Q(u,\bar b,\bar a)<m\). Such pairs exist for each \(\eta>0\). The
displayed identity gives the same quotient for every pair with the same
difference, and the ordinary real limit as \(\delta\downarrow0\) is
\(\log u\). Thus this condition defines exactly \(z=\log u\) without
parameters. Inversion gives (ii). \(\square\)

\textbf{Comparison with the o-minimal case.} Miller also extracts a
logarithm from varying powers {[}13, proof of Proposition 5.2,
pp.~92--93{]}. On an open cell he differentiates \(x^{p(a)}\) in a
parameter direction and divides by \(x^{p(a)}\), obtaining a partial
derivative of \(p\) times \(\log x\). Here the derivative in Step 3 is
taken in the input variable at \(1\). Step 4 uses differences of the
resulting bounded exponents, so the parameter set need contain no curve.

Suppose the ordered real field expanded by the base table is o-minimal.
Applied to the family from Step 2, Miller's results {[}12, 13{]} give
parameter-free definability of the exponential in this expansion. Indeed
the family extends by zero outside its definable domain, and infinitely
many distinct powers rule out polynomial boundedness. The real field
with the table is interpreted in the base by differences of positives as
in Lemma 7, using only the arithmetic part of that interpretation. Steps
3 and 4 give a direct argument without any tameness assumption.

\textbf{On the hypotheses.} Infinitude is necessary for the general
equivalence. For \(h_0(a)=a-1\), any nonempty finite set of positive
rational exponents satisfies (i) by Theorem 13. Yet (ii) fails, since
the base table is semialgebraic and the exponential would give
irrational positive powers with parameters, contradicting Lemma 11. The
family restriction also matters. Proposition 10 gives uniform recovery
for \((a-1)^p\) even though the member at \(p=1\) does not define the
exponential.

\Needspace{9\baselineskip}
\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) assisted with mathematical research, proof development, drafting and revision. Anthropic Claude Opus 5.6 reviewed the manuscript and proposed proof strategies and extensions, including contributions to Theorem~14 and Proposition~17. Google Gemini 3.1 Pro reviewed the manuscript.

\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\bibitem{r1} D. Gronau, \href{https://eqworld.ipmnet.ru/en/methods/fe/Gronau2000.pdf}{A remark on Sincov's functional equation}, Notices of the South African Mathematical Society 31 (2000), 1--8.
\bibitem{r2} K. W. Johnson and P. Vojtěchovský, \href{https://doi.org/10.1007/BF02942039}{Right division in groups, Dedekind--Frobenius group matrices, and Ward quasigroups}, Abhandlungen aus dem Mathematischen Seminar der Universität Hamburg 75 (2005), 121--136.
\bibitem{r3} E. Kato, \href{https://hexagonmath.org/2612.06091v2}{Abel functions for exponential maps: Kneser's construction, sharp growth and analytic dependence}, Hexagon 2612.06091v2 (2026).
\bibitem{r4} N. H. Bingham, C. M. Goldie and J. L. Teugels, \href{https://doi.org/10.1017/CBO9780511721434}{Regular Variation}, Cambridge University Press, 1987.
\bibitem{r5} A. Charpentier and J. Segers, \href{https://doi.org/10.1016/j.jmva.2008.12.015}{Tails of multivariate Archimedean copulas}, Journal of Multivariate Analysis 100 (2009), 1521--1537.
\bibitem{r6} Y. Peterzil, \href{https://doi.org/10.2307/2275107}{Reducts of some structures over the reals}, Journal of Symbolic Logic 58 (1993), 955--966.
\bibitem{r7} A. Seidenberg, \href{https://doi.org/10.2307/1969640}{A new decision method for elementary algebra}, Annals of Mathematics 60 (1954), 365--374.
\bibitem{r8} P. Hieronymi and E. Walsberg, \href{https://doi.org/10.1007/s00029-021-00668-9}{A tetrachotomy for expansions of the real ordered additive group}, Selecta Mathematica 27 (2021), Article 54. \href{https://arxiv.org/abs/1709.03150}{Preprint, Fact 1.1}.
\bibitem{r9} D. Marker, Y. Peterzil and A. Pillay, \href{https://doi.org/10.2307/2275179}{Additive reducts of real closed fields}, Journal of Symbolic Logic 57 (1992), 109--117.
\bibitem{r10} P. Hieronymi and M. Tychonievich, \href{https://doi.org/10.1090/S0002-9939-2014-12023-5}{Interpreting the projective hierarchy in expansions of the real line}, Proceedings of the American Mathematical Society 142 (2014), 3259--3267. \href{https://arxiv.org/abs/1203.6299v3}{Preprint, version 3}.
\bibitem{r11} P. Hieronymi, \href{https://doi.org/10.1016/j.apal.2019.05.001}{When is scalar multiplication decidable?}, Annals of Pure and Applied Logic 170 (2019), 1162--1175. \href{https://arxiv.org/abs/1505.08055}{Preprint, Theorem A}.
\bibitem{r12} C. Miller, \href{https://doi.org/10.1090/S0002-9939-1994-1195484-5}{Exponentiation is hard to avoid}, Proceedings of the American Mathematical Society 122 (1994), 257--259.
\bibitem{r13} C. Miller, \href{https://doi.org/10.1016/0168-0072\%2894\%2990048-5}{Expansions of the real field with power functions}, Annals of Pure and Applied Logic 68 (1994), 79--94.
\bibitem{r14} J. Maříková and E. Walsberg, \href{https://doi.org/10.4064/fm170727-14-5}{Hausdorff dimension of metric spaces definable in o-minimal expansions of the real field}, Fundamenta Mathematicae 265 (2024), 197--214. \href{https://arxiv.org/abs/1510.07196v1}{Preprint, Theorem 3.2 and Fact 3.3}.
\bibitem{r15} E. Kato, \href{https://hexagonmath.org/2612.08229v2}{Change of base in tetration defines the integers}, Hexagon 2612.08229v2 (2026).
\bibitem{r16} E. Kato, \href{https://hexagonmath.org/2612.10176v2}{Defining the Integers from Pairs of Individually O-Minimal Iteration Structures}, Hexagon 2612.10176v2 (2026).
\end{thebibliography}
\endgroup
\end{document}